\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\LL}{\operatorname{LL}}
\newcommand{\LR}{\operatorname{LR}}
\newcommand{\RR}{\operatorname{RR}}
\newcommand{\Sop}{\operatorname{S}}
\begin{document}
\title{Multilinear identities of mutations of perm algebras}
\hypersetup{pdftitle={Multilinear identities of mutations of perm algebras},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 28 December 2026}
\maketitle
\begin{abstract}
A perm algebra is an associative algebra with $abc=bac$ for all $a,b,c$. Its $(p,q)$-mutation has the product $\langle a,b\rangle=(ap)b-(bq)a$. Kaygorodov and Mashurov conjectured that over a field of characteristic zero every multilinear identity of mutations of perm algebras follows from six identities $f$, $\mathcal{WA}$, $\overline H$, $\overline I$, $P_1$, $P_2$ of degrees three and four. We prove a stronger statement: over every field in which $6$ is invertible, the four identities $f$, $\mathcal{WA}$, $P_1$, $P_2$ suffice. For $n\ge3$ the multilinear part of degree $n$ of the relatively free algebra has dimension $n+(n-1)^2$. These results are formalized in Lean~4. A computation shows that none of the four identities can be omitted, and that in characteristics $2$ and $3$ the six identities do not suffice.
\end{abstract}

\section{Introduction}
The \emph{mutation product} in an algebra with product written by juxtaposition, for fixed elements $p$ and $q$, is
\[\langle a,b\rangle=(ap)b-(bq)a.\]
The resulting algebra is the $(p,q)$-mutation. A \emph{perm algebra} is an associative algebra with
\[abc=bac\qquad\text{for all }a,b,c.\]
The \emph{free special} mutation algebra $P_{p,q}(X)$ is the subalgebra generated by $X$ inside the $(p,q)$-mutation of the free perm algebra on $X\cup\{p,q\}$. A multilinear polynomial is an identity of mutations of perm algebras if it vanishes under every substitution in every such mutation. It is enough to test this in the free special algebra, since every substitution in a mutation of a perm algebra factors through it.

Write $\langle a,b,c\rangle=\langle\langle a,b\rangle,c\rangle-\langle a,\langle b,c\rangle\rangle$ for the associator of the mutation product, and $a\bullet b=\langle a,b\rangle+\langle b,a\rangle$. Kaygorodov and Mashurov \cite{km} state the following conjecture in Section~5 of their paper.

\medskip\noindent\textbf{Conjecture} \cite{km}. \emph{Every multilinear identity in the mutation of a $\mathfrak{perm}$ algebra over a field of characteristic zero is a consequence of the following identities:}
\[
f(a,b,c)=0,\quad \mathcal{WA}(a,b,c)=0,\quad \overline H(a,b,c,d)=0,\quad \overline I(a,b,c,d)=0,
\]
\emph{and two additional identities in degree four:}
\begin{align*}
&\langle\langle\langle a,b\rangle,c\rangle,d\rangle+\langle\langle\langle c,d\rangle,a\rangle,b\rangle
=\langle\langle\langle a,d\rangle,c\rangle,b\rangle+\langle\langle\langle c,b\rangle,a\rangle,d\rangle,\\
&\langle\langle a,b\rangle,\langle d,c\rangle\rangle+\langle\langle c,\langle b,a\rangle\rangle,d\rangle+\langle\langle\langle b,a\rangle,c\rangle,d\rangle\\
&\qquad=\langle\langle\langle a,b\rangle,d\rangle,c\rangle+\langle\langle\langle b,c\rangle,a\rangle,d\rangle+\langle\langle\langle c,a\rangle,b\rangle,d\rangle.
\end{align*}

\medskip

Here the six identities are as follows. Put $v=(x_1,x_3,x_2)$. Then
\begin{align*}
f(x_1,x_2,x_3)&=\sum_{\sigma\in S_3}\operatorname{sgn}(\sigma)\langle\langle x_{\sigma(1)},x_{\sigma(2)}\rangle,x_{\sigma(3)}\rangle,\\
\mathcal{WA}(x_1,x_2,x_3)&=\langle x_1,x_2,x_3\rangle+\langle x_2,x_3,x_1\rangle-\langle x_2,x_1,x_3\rangle,\\
\overline H(x_1,x_3,x_2,x_4)&=\sum_{\sigma\in S_3}\Bigl(\langle\langle v_{\sigma(1)},v_{\sigma(2)}\rangle,\langle v_{\sigma(3)},x_4\rangle\rangle-\langle v_{\sigma(1)},\langle\langle v_{\sigma(2)},v_{\sigma(3)}\rangle,x_4\rangle\rangle\Bigr),\\
\overline I(x_1,x_3,x_2,x_4)&=\langle x_2,x_1\bullet x_4,x_3\rangle-\langle x_2,x_4,x_3\rangle\bullet x_1-\langle x_2,x_1,x_3\rangle\bullet x_4.
\end{align*}
We call the two degree-four identities $P_1$ and $P_2$, in the order displayed above: $P_1$ is the first displayed equation and $P_2$ is the second. They are the polynomials \texttt{deg4PermPoly1} and \texttt{deg4PermPoly2} in the formalization of \cite{fp} used below.

We use one fact from \cite{km}: for $n>2$ the multilinear part of degree $n$ of $P_{p,q}(X)$ with $|X|=n$ has dimension $n+(n-1)^2$ (Theorem~5 of \cite{km}; the formalization \cite{fp} proves it over every field). Kaygorodov and Mashurov note after the conjecture that this gives a lower bound for the multilinear part of the free algebra modulo the six identities. They also prove the case $n=3$ of the conjecture and report that it holds in degrees up to seven. We prove the matching upper bound for the free algebra modulo four of the identities.

\begin{theorem}\label{thm:main}
Let $K$ be a field in which $6$ is invertible.
\begin{enumerate}
\item[(a)] Every multilinear identity of the mutations of perm $K$-algebras is a consequence of the four identities $f$, $\mathcal{WA}$, $P_1$ and $P_2$. In particular the conjecture above holds.
\item[(b)] For $n\ge3$, the multilinear part of degree $n$ of the free algebra modulo the four identities has dimension $n+(n-1)^2$. The same holds modulo the six identities.
\end{enumerate}
\end{theorem}

So $\overline H$ and $\overline I$ follow from the other four. For $\overline H$ this holds over the integers: if $P_2(a,b,c,d)$ denotes the left side minus the right side of the second equation above, then
\begin{equation}\label{eq:hbar}
\begin{aligned}
\overline H(a,b,c,d)={}&\sum\bigl(\mathcal{WA}(u,\langle v,w\rangle,d)+P_2(u,v,w,d)\bigr)\\
&+2\langle\mathcal{WA}(a,b,c)+\mathcal{WA}(a,c,b),d\rangle+4\langle\mathcal{WA}(b,a,c)+\mathcal{WA}(c,a,b),d\rangle,
\end{aligned}
\end{equation}
where the sum runs over the six orderings $(u,v,w)$ of $a,b,c$.

\begin{remark}
The following facts come from exact rank computations; they are not part of the formalization. In characteristic $0$ none of the four identities can be omitted. In degree three the multilinear part has dimension $7$ modulo $f$ and $\mathcal{WA}$, but $8$ without $f$ and $11$ without $\mathcal{WA}$. In degree four it has dimension $13$ modulo the four identities, but $18$ without $P_1$ and $27$ without $P_2$. In characteristics $2$ and $3$ the multilinear part of degree four modulo all six identities has dimension $14$, while the multilinear part of the free special algebra has dimension $13$. So over these fields there is a multilinear identity of degree four that does not follow from the six identities, and the assumption on $6$ in Theorem~\ref{thm:main} is necessary.
\end{remark}

The proof works in the quotient by the four identities. There the product is written by juxtaposition. The four identities become
\begin{align*}
&(ab)c+(bc)a+(ca)b-(ac)b-(ba)c-(cb)a=0,\\
&(ab)c+(bc)a+b(ac)-a(bc)-b(ca)-(ba)c=0,\\
&((ab)c)d+((cd)a)b-((ad)c)b-((cb)a)d=0,\\
&(ab)(dc)+(c(ba))d+((ba)c)d-((ab)d)c-((bc)a)d-((ca)b)d=0,
\end{align*}
for all elements $a,b,c,d$.

\section{Notation and the quotient by four identities}
Let $F_n$ be the free nonunital nonassociative $K$-algebra on $x_1,\dots,x_n$. Let $I_4$ be the $T$-ideal generated by all substitutions of the four identities, and let $Q_4=F_n/I_4$. Let $\mathrm{ml}_4$ be the multilinear part of degree $n$ of $Q_4$, that is, the image of the multilinear polynomials in $F_n$. In $Q_4$ the four identities above hold for all elements. Since $6$ is invertible in $K$, we also have $6y=0\Rightarrow y=0$ for every $y\in Q_4$.

Most lemmas are proved in an arbitrary $K$-algebra $A$ whose product, written by juxtaposition, satisfies the four displayed identities and $6y=0\Rightarrow y=0$. They are then applied in $Q_4$, with $x_i$ denoting the image of the $i$-th free generator. Three expressions occur throughout:
\begin{align*}
\LL(a,b;c)&=a(bc)-b(ac),\\
\LR(a,b;c)&=a(cb)-(ac)b,\\
\RR(a,b;c)&=(cb)a-(ca)b.
\end{align*}
We write $C$ for any one of $\LL,\LR,\RR$, and $C'$ for any one of $\LL,\LR,\RR$, chosen independently of $C$. Each $C$ is additive in each slot. We also write $L_a(y)=ay$, $R_a(y)=ya$, and $\Sop_e(y)=ey+ye$.

\section{Identities of degree three and four}
We need four consequences of degree three and seventeen of degree four. Each of them is a linear combination, with coefficients in $\mathbb Z[1/6]$, of substitutions of the four identities, some of them multiplied by one more element on the left or on the right, and of $\overline H$, which is covered by \eqref{eq:hbar}. The combinations for degree four have up to $99$ terms. They were found by computer and are written out in the Lean files \path{PmIdent.lean}, \path{PmIdentLR.lean} and \path{PmIdentRR.lean}: there $6$ times the claimed identity is written as an integer combination, and then the factor $6$ is cancelled.

The four of degree three are antisymmetry of $\LR$ in the first two slots,
\[\LR(a,b;c)+\LR(b,a;c)=0,\]
and the three cyclic relations, for each $C$,
\[C(a,b;c)+C(b,c;a)+C(c,a;b)=0.\]
Antisymmetry of $\LL$ and $\RR$ in the first two slots is immediate from their definitions.

The seventeen of degree four are the following. For each $C\in\{\LL,\LR,\RR\}$ there are five:
\begin{align*}
C(ad,b;c)&=aC(d,b;c)+C(a,b;c)d,\\
C(a,b;cd)&=dC(a,b;c)+C(a,b;c)d=\Sop_d C(a,b;c),\\
C(a,b;cd)&=C(a,b;dc),\\
dC(a,b;c)&=cC(a,b;d),\\
C(a,b;c)d&=C(a,b;d)c,
\end{align*}
for all $a,b,c,d$. The remaining two are
\[\LR(a,b;c)d=d\LL(a,b;c),\qquad \RR(a,b;c)d=d\LR(a,b;c).\]

One further degree-three expansion is used repeatedly. Direct expansion gives, in any algebra,
\begin{equation}\label{eq:switch}
a(bc)-a(cb)=f(a,b,c)+\LR(a,c;b)-\LR(a,b;c)+\RR(a,b;c)-\RR(a,c;b),
\end{equation}
where $f(a,b,c)$ is the left side of the first displayed identity in Section~1. In $A$ the term $f(a,b,c)$ is $0$.

\section{Commutation of the operators}
Fix $C$ and elements $e,a,d,b,c$. Put
\begin{align*}
P(C;e,a,d,b,c)&=\Sop_e\bigl(aC(d,b;c)\bigr)-a\Sop_e C(d,b;c),\\
Q(C;e,d,a,b,c)&=\Sop_e\bigl(C(a,b;c)d\bigr)-\bigl(\Sop_e C(a,b;c)\bigr)d.
\end{align*}
Thus $P$ is the commutator $[\Sop_e,L_a]$ applied to $C(d,b;c)$, and $Q$ is $[\Sop_e,R_d]$ applied to $C(a,b;c)$.

Expand $C(ad,b;ce)$ in the two possible orders, first in the first slot and then in the third, or first in the third slot and then in the first. The slot identities of Section~3 give the same element both times. Collecting terms gives
\begin{equation}\label{eq:PQ}
P(C;e,a,d,b,c)+Q(C;e,d,a,b,c)=0.
\end{equation}

The expression $P$ is alternating in $a,d,b$. Indeed, first, $P(C;e,a,d,b,c)=-P(C;e,a,b,d,c)$ because $C(d,b;c)=-C(b,d;c)$ and $P$ is linear in the value $C(d,b;c)$ to which $[\Sop_e,L_a]$ is applied, with $a$ fixed. Second, $Q(C;e,d,a,b,c)=-Q(C;e,d,b,a,c)$ for the same reason. Using \eqref{eq:PQ} twice, once with $(a,d,b)$ and once with $(b,d,a)$, gives $P(C;e,a,d,b,c)=-P(C;e,b,d,a,c)$. A cyclic permutation of three elements is the product of two swaps, so $P$ is unchanged by cyclic permutations of $a,d,b$.

The cyclic relation for $C$ gives, for every ordered choice of four elements, a relation among values of $P$. Namely, applying $[\Sop_e,L_a]$ to $C(d,b;c)+C(b,c;d)+C(c,d;b)=0$ and using linearity gives
\[P(a,d,b;c)+P(a,b,c;d)+P(a,c,d;b)=0,\]
where we write $P(a,d,b;c)$ for $P(C;e,a,d,b,c)$. The same holds with the distinguished first entry replaced by $b$, $d$ or $c$:
\begin{align*}
P(b,a,d;c)+P(b,d,c;a)+P(b,c,a;d)&=0,\\
P(d,b,a;c)+P(d,a,c;b)+P(d,c,b;a)&=0,\\
P(c,a,d;b)+P(c,d,b;a)+P(c,b,a;d)&=0.
\end{align*}
Rewrite every term by cyclic permutation and antisymmetry in the first three entries. Write $T=P(a,d,b;c)$, $T_1=P(a,b,c;d)$, $T_2=P(b,d,c;a)$ and $T_3=P(a,c,d;b)$. The four relations become
\[T+T_1+T_3=0,\quad T+T_2+T_1=0,\quad T+T_3+T_2=0,\quad -T_3-T_2-T_1=0.\]
For example $P(c,a,d;b)=-T_3$ by swapping the first two entries, $P(c,d,b;a)=-T_2$ by swapping the first and third entries of $T_2$, and $P(c,b,a;d)=-T_1$ by swapping the first and third entries of $T_1$; the other rewrites are cyclic permutations. Adding the first three relations and twice the fourth gives $3T=0$. Since $6T=0$ implies $T=0$ in $A$, already $3T=0$ implies $T=0$ because $6T=2(3T)$. Hence $P=0$ for all choices. By \eqref{eq:PQ} also $Q=0$. In other words, $\Sop_e$ commutes with every $L_a$ and every $R_a$ on every value $C(d,b;c)$:
\begin{equation}\label{eq:comm}
\Sop_e(aC(d,b;c))=a\Sop_e C(d,b;c),\qquad \Sop_e(C(a,b;c)d)=(\Sop_e C(a,b;c))d.
\end{equation}

It follows that $C'(x,y;C(a,b;c))=0$ for all $x,y,a,b,c$ and all choices of $C,C'$. First, by the slot identity in the third argument twice,
\[C'(x,y;(bc)a)=\Sop_a\Sop_c C'(x,y;b).\]
The operators $\Sop_a$ and $\Sop_c$ commute on $C'(x,y;b)$ by \eqref{eq:comm}, applied with $L_c$ and $R_c$. Hence the right side is symmetric in $a$ and $c$. By the symmetry $C'(x,y;uv)=C'(x,y;vu)$ it is also symmetric in $b$ and $c$, after writing $C'(x,y;(bc)a)=\Sop_a C'(x,y;bc)$ and $C'(x,y;bc)=\Sop_c C'(x,y;b)$. So $C'(x,y;(bc)a)$ is symmetric in $a,b,c$. Since also $C'(x,y;a(bc))=C'(x,y;(bc)a)$, the value $C'(x,y;w)$ is the same for all twelve bracketed words $w$ of degree three in $a,b,c$. Each of $\LL(a,b;c)$, $\LR(a,b;c)$ and $\RR(a,b;c)$ is a difference of two of these words, and $C'$ is additive in the third argument. Therefore
\begin{equation}\label{eq:nest}
C'(x,y;C(a,b;c))=0\qquad\text{for all }x,y,a,b,c.
\end{equation}

\section{Good elements}
An element $k\in A$ is \emph{good} if the following hold for all $x,y,c,d$:
\begin{align*}
\LL(x,y;k)=\LR(x,y;k)=\RR(x,y;k)&=0,\\
x(ky)&=y(kx),\\
(cd)k&=d(ck)+(ck)d,\\
k(cd)&=d(kc)+(kc)d.
\end{align*}
The set of good elements is closed under addition and scalar multiplication, directly from the definitions. Every value $C(a,b;c)$ is good. The first line is \eqref{eq:nest}. For the third line, with $k=C(a,b;e)$, the swap and slot identities give
\[(cd)k=eC(a,b;cd)=e\Sop_d C(a,b;c),\]
and \eqref{eq:comm} moves $\Sop_d$ past $L_e$, after which the swap identity gives $d(ck)+(ck)d$. The fourth line is similar, with $\Sop_d$ moved past $R_e$. For the second line, the swap and symmetry identities give $(cd)k=(dc)k$. Expanding both sides by the third line gives $d(ck)+(ck)d=c(dk)+(dk)c$. The vanishing $\LL(d,c;k)=0$ gives $d(ck)=c(dk)$, and cancelling gives $(ck)d=(dk)c$. The vanishing $\LR(c,d;k)=0$ gives $(ck)d=c(kd)$, and $\LR(d,c;k)=0$ gives $(dk)c=d(kc)$. Hence $c(kd)=d(kc)$, which is the second line with $x=c$ and $y=d$.

The good set is closed under left and right multiplication. Let $k$ be good and let $z\in A$. By the symmetry identity and the slot identity in the third argument,
\[C(x,y;zk)=C(x,y;kz)=\Sop_z C(x,y;k)=0.\]
So the first line holds for $zk$ and $kz$. In other words, for $m=k$, $m=zk$ and $m=kz$ we have
\[x(ym)=y(xm),\qquad x(my)=(xm)y,\qquad (my)x=(mx)y.\]
With these rules and the last three lines for $k$ we get the last three lines for $zk$:
\begin{align*}
x((zk)y)&=x(z(ky))=z(x(ky))=z(y(kx))=y(z(kx))=y((zk)x),\\
(cd)(zk)&=z((cd)k)=z(d(ck))+z((ck)d)=d(z(ck))+(z(ck))d,\qquad z(ck)=c(zk),\\
(zk)(cd)&=z(k(cd))=z(d(kc))+z((kc)d)=d(z(kc))+(z(kc))d,\qquad z(kc)=(zk)c,
\end{align*}
and for $kz$:
\begin{align*}
x((kz)y)&=x((ky)z)=(x(ky))z=(y(kx))z=y((kx)z)=y((kz)x),\\
(cd)(kz)&=((cd)k)z=(d(ck))z+((ck)d)z=d((ck)z)+((ck)z)d,\qquad (ck)z=c(kz),\\
(kz)(cd)&=(k(cd))z=(d(kc))z+((kc)d)z=d((kc)z)+((kc)z)d,\qquad (kc)z=(kz)c.
\end{align*}
Hence products of good elements with arbitrary elements on either side are good. In particular the ideal generated by all values $C(a,b;c)$ consists of good elements.

\section{Operator words}
Fix elements $x_i$ of $A$, called generators. An \emph{operator word} is built from a value $C(x_a,x_b;x_c)$ by repeatedly applying operators $L_{x_i}$ and $R_{x_i}$. Precisely, for a kind $t\in\{\LL,\LR,\RR\}$, labels $a,b$, a list of operators $\mathrm{os}$ and a list of labels $l$, define $V_t(a,b;\mathrm{os};l)$ recursively: if $\mathrm{os}$ is empty and $l=[c]$ then $V=C_t(x_a,x_b;x_c)$; if $\mathrm{os}=o::\mathrm{os}'$ and $l=i::l'$ then $V=\mathrm{op}_o(x_i,V_t(a,b;\mathrm{os}';l'))$, where $\mathrm{op}_o(u,y)$ is $uy$ if $o=L$ and $yu$ if $o=R$. So the list $l$ has one more entry than $\mathrm{os}$. For a multiset $M$ of labels let $\mathcal S(M)$ be the span of the operator words $V_t(a,b;\mathrm{os};l)$ with $\{a\}+\{b\}+l=M$ as multisets. Every element of $\mathcal S(M)$ is good: an operator word is obtained from a value $C(x_a,x_b;x_c)$ by iterated multiplication, so it is good by Section~5, and $\mathcal S(M)$ is closed under sums and scalars.

Two operations stay inside these spans. Applying $L_{x_i}$ or $R_{x_i}$ to an element of $\mathcal S(M)$ gives an element of $\mathcal S(M+\{i\})$, by definition of an operator word. More generally, if $y\in\mathcal S(M)$ and $w$ is a word in the generators $x_i$ of multidegree $N$, then $wy$ and $yw$ lie in $\mathcal S(N+M)$. This is proved by induction on $w$. For a generator it is the preceding sentence. For $w=uv$, goodness of $y$ gives $(uv)y=v(uy)+(uy)v$ and $y(uv)=v(yu)+(yu)v$ by the third and fourth defining lines of a good element; the induction hypothesis places $uy$, $yu$ in the appropriate spans, and applying $v$ and its operators again places the results in $\mathcal S(N+M)$.

Every value $C(u,v,w)$ of words lies in the span of its multidegree. To see this, first let the first two arguments be generators. Induct on $w$: if $w$ is a generator this is the empty operator word; if $w=w_1w_2$ then the slot identity in the third argument writes $C(x_a,x_b;w_1w_2)$ as a sum of a left and a right multiple of $C(x_a,x_b;w_1)$ by the word $w_2$, which lies in the span by the preceding paragraph and the induction hypothesis. Next let the second argument be a generator and induct on the first argument $u$, using the slot identity in the first argument in the same way. Finally induct on the second argument $v$, using antisymmetry to move the induction to the first argument. Thus $C(u,v,w)\in\mathcal S(M+N+P)$ when $u,v,w$ have multidegrees $M,N,P$.

Labels and operators in an operator word can be permuted. For a good element $k$ and any labels $u,v$ and operators $o,o'$,
\[\mathrm{op}_o(u,\mathrm{op}_{o'}(v,k))=\mathrm{op}_o(v,\mathrm{op}_{o'}(u,k)).\]
For $(o,o')=(L,L)$ this is $u(vk)=v(uk)$, from $\LL(u,v;k)=0$; for $(L,R)$ it is $u(kv)=v(ku)$, the second defining line of goodness; for $(R,L)$ it is $(vk)u=(uk)v$, that is, $v(ku)=u(kv)$ by $\LR(v,u;k)=\LR(u,v;k)=0$, which is the second defining line again; for $(R,R)$ it is $(kv)u=(ku)v$, from $\RR(u,v;k)=0$. Induction on a permutation of the label list $l$, whose adjacent transpositions are exactly this identity, with the innermost adjacent transposition given by the swap identities of Section~3, shows that $V_t(a,b;\mathrm{os};l)$ is unchanged when $l$ is replaced by a permutation of $l$.

Operators can also be permuted. For a good element $k$,
\[\mathrm{op}_o(u,\mathrm{op}_{o'}(v,k))=\mathrm{op}_{o'}(u,\mathrm{op}_o(v,k)).\]
For $o=o'$ there is nothing to prove. The case $(o,o')=(L,R)$ is $u(kv)=(vk)u$: the left side equals $v(ku)$ by goodness, and $v(ku)=(vk)u$ by $\LR(v,u;k)=0$. The case $(R,L)$ is symmetric. Induction on a permutation of $\mathrm{os}$ therefore shows that $V_t(a,b;\mathrm{os};l)$ is unchanged when the operators are permuted, with labels fixed.

Antisymmetry and the cyclic relation pass to operator words, at the innermost value: $V_t(b,a;\mathrm{os};l)=-V_t(a,b;\mathrm{os};l)$, and if the last label is $c$ and the remaining labels form a list $l_0$ then
\[V_t(a,b;\mathrm{os};l_0{++}[c])+V_t(b,c;\mathrm{os};l_0{++}[a])+V_t(c,a;\mathrm{os};l_0{++}[b])=0.\]
Both are proved by induction on $\mathrm{os}$, applying the operator to the corresponding identity for $C$ at the innermost step. Finally, a right operator at the innermost position changes the kind: for every list $\mathrm{os}$,
\[V_{\LR}(a,b;\mathrm{os}{++}[R];l)=V_{\LL}(a,b;\mathrm{os}{++}[L];l),\qquad V_{\RR}(a,b;\mathrm{os}{++}[R];l)=V_{\LR}(a,b;\mathrm{os}{++}[L];l),\]
by induction on $\mathrm{os}$, with the last step given by the two conversion identities of Section~3.

\section{Reduction of arbitrary words}
Let $\mathrm{rn}(x_{i_1},\dots,x_{i_r})=x_{i_1}(x_{i_2}(\cdots x_{i_r}))$ be the right-normed product. We compare an arbitrary word with right-normed products modulo the spans $\mathcal S(M)$.

First, let $u$ be a word of multidegree $M$. There is an ordering $l$ of $M$ such that $u-\mathrm{rn}(l)\in\mathcal S(M)$, and moreover $u\,\mathrm{rn}(l')-\mathrm{rn}(l{++}l')\in\mathcal S(M+l')$ for every nonempty list $l'$. Induct on $u$. If $u=x_i$, take $l=[i]$; then $\mathrm{rn}([i])=x_i$ and $x_i\mathrm{rn}(l')=\mathrm{rn}(i::l')$ by definition. If $u=vw$, take orderings $l$ of the multidegree of $v$ and $m$ of the multidegree of $w$ given by the induction hypothesis. Then
\[vw-\mathrm{rn}(l{++}m)=v(w-\mathrm{rn}(m))+\bigl(v\mathrm{rn}(m)-\mathrm{rn}(l{++}m)\bigr),\]
where the first summand is in $\mathcal S(M)$ because a word applied to an element of a span stays in the span after adding multidegrees, as in Section~6, and the second summand is in $\mathcal S(M)$ by the induction hypothesis for $v$ applied to the list $m$. The second assertion for $vw$ is the same computation with an appended list $l'$: $(vw)\mathrm{rn}(l')- \mathrm{rn}((l{++}m){++}l')$ is the sum of three elements: the element $(vw)\mathrm{rn}(l')-v(w\mathrm{rn}(l'))=-\LR(v,\mathrm{rn}(l');w)$, which is in the required span by Section~6; $v$ applied to $w\mathrm{rn}(l')-\mathrm{rn}(m{++}l')$, which is in the required span by the induction hypothesis for $w$ and Section~6, and $v\mathrm{rn}(m{++}l')-\mathrm{rn}(l{++}(m{++}l'))$, which is in the required span by the induction hypothesis for $v$.

Next, right-normed products of the same multidegree agree modulo the span when the length is at least three. Fix a first label $i$. If $l$ and $l'$ are permutations of each other then $\mathrm{rn}(i::l)-\mathrm{rn}(i::l')\in\mathcal S(\{i\}\cup l)$. Induct on the permutation. Extending the permutation by one label at the head applies $L_{x_i}$ to the difference. For an adjacent swap of labels $j,k$ followed by a nonempty tail $s$, the difference of the two right-normed products is $x_i$ applied to $\LL(x_j,x_k;\mathrm{rn}(s))$, which lies in the span by Section~6 and is preserved under applying $x_i$. For an adjacent swap with empty tail, the difference is $x_i(x_jx_k)-x_i(x_kx_j)$. By \eqref{eq:switch} this is $f(x_i,x_j,x_k)$ plus four values of $\LR$ and $\RR$ on generators. The $f$ term is $0$ in $A$, and each $\LR$ or $\RR$ value lies in the span by Section~6.

Now let $l$ and $l'$ have length at least three and be permutations of each other. Write $l=i::t$ and $l'=j::t'$. If $i=j$, the preceding paragraph applies. Otherwise $j$ occurs in $t$. Let $s$ be the list $t$ with $j$ removed; since $l$ has length at least three, $s$ is nonempty. Permuting the tail of $l$ gives $\mathrm{rn}(l)-\mathrm{rn}(i::j::s)\in\mathcal S$. Permuting the tail of $l'$ gives $\mathrm{rn}(l')-\mathrm{rn}(j::i::s)\in\mathcal S$. Also $\mathrm{rn}(i::j::s)-\mathrm{rn}(j::i::s)=\LL(x_i,x_j;\mathrm{rn}(s))$, which lies in the span by Section~6. Adding the three differences with suitable signs gives $\mathrm{rn}(l)-\mathrm{rn}(l')\in\mathcal S(l)$.

Combining the two steps: if $u$ is a word whose list of labels $l$ has length at least three, then $u-\mathrm{rn}(l)\in\mathcal S(l)$. Indeed, the first step gives an ordering $m$ of $l$ with $u-\mathrm{rn}(m)\in\mathcal S(l)$; the second gives $\mathrm{rn}(m)-\mathrm{rn}(l)\in\mathcal S(l)$; add them.

\section{Counting in degree \texorpdfstring{$n$}{n}}
Let $n=m+3$ with $m\ge0$, and work in $Q_4$. In this section and the next we number the generators from $0$ and write $x_0,\dots,x_{n-1}$ for their images. A multilinear word of degree $n$ uses each label once. By Section~7 it differs from the single right-normed product $\mathrm{rn}(x_0,\dots,x_{n-1})$ by an element of $\mathcal S(\{0,\dots,n-1\})$. So it suffices to show that $\mathcal S(\{0,\dots,n-1\})$ is contained in the span of the $n(n-1)$ operator words found below. These words together with the one right-normed product then span $\mathrm{ml}_4$.

Take an operator word $V_t(a,b;\mathrm{os};l)$ using every label once. There are $m=n-3$ operators. By the label permutation property of Section~6, the list $l$ may be replaced by any ordering of the remaining labels. By antisymmetry and the cyclic relation for operator words, the pair $(a,b)$ may be replaced by a pair with first entry $0$: if $a=0$ there is nothing to do; if $b=0$ then $V_t(a,0;\mathrm{os};l)=-V_t(0,a;\mathrm{os};l)$; otherwise $0$ is the last label of $l$ after a permutation, say $l$ is a permutation of $l_0{++}[0]$, and the cyclic relation for $(a,b,0)$ expresses $V_t(a,b;\mathrm{os};l_0{++}[0])$ as $-V_t(b,0;\mathrm{os};l_0{++}[a])-V_t(0,a;\mathrm{os};l_0{++}[b])$, and the first of these is $V_t(0,b;\mathrm{os};l_0{++}[a])$ by antisymmetry. Thus $b$ can be taken to be one of the $n-1$ labels $1,\dots,n-1$, and $l$ can then be taken to be the remaining labels in increasing order.

The operators can be permuted so that all left operators, counted by a number $r$ with $0\le r\le m$, come before all right operators. There are $m+1$ values for $r$. If $t=\LL$, these are $m+1$ kinds. If $t=\LR$ and some operator is a right operator, permute a right operator to the innermost position; the conversion identity of Section~6 changes the word to an $\LL$ word. If no operator is a right operator, keep the single $\LR$ kind with all operators left. If $t=\RR$ and some operator is a right operator, permute a right operator to the innermost position and convert to an $\LR$ word, which the preceding case reduces to an $\LL$ word or keeps as the all-left $\LR$ kind. If no operator is a right operator, keep the single all-left $\RR$ kind. Hence for each of the $n-1$ choices of $b$ there are $(m+1)+2=n$ kinds. With the one right-normed product, the spanning set has
\[n(n-1)+1=n+(n-1)^2\]
elements. Therefore $\dim_K\mathrm{ml}_4\le n+(n-1)^2$ for $n\ge3$, when $6$ is invertible in $K$.

\section{Evaluation in the free special algebra and degrees at most two}
Let $P_{p,q}(X)$ be the free special mutation algebra, that is, the subalgebra generated by $X$ in the mutation of the free perm algebra on $X\cup\{p,q\}$, and let its multilinear part of degree $n$ be as in \cite{km}. Evaluation of a free nonassociative polynomial in the mutation generators gives a linear map from $F_n$ to this algebra, extended to $Q_4$ because the four identities vanish in every mutation of a perm algebra, hence in the free special algebra. The induced map $\mathrm{ml}_4\to P_{p,q}(X_n)$ on multilinear parts has the following two properties; they are the statements \texttt{evalSpec\_mem\_multilinear} and \texttt{exists\_multilinear\_evalSpec\_eq} in the Lean file \path{PmEval.lean}, which repeats the argument used inside the proof of the lower bound in the upstream file \path{OpenQuestion.lean} of \cite{fp}.
\begin{enumerate}
\item A multilinear polynomial maps to a multilinear element: a magma word maps to an element of the free perm algebra of fixed multidegree given by its variable counts, so a word using each variable once maps into the multilinear part.
\item The map onto the multilinear part is surjective: every element of the free special algebra is an evaluation, by induction on the generation of the subalgebra from $X$; given a multilinear element in the image and an arbitrary preimage, keeping only the multilinear magma words in the preimage does not change the multilinear component of the evaluation, since components of other multidegrees lie in other direct summands of the free perm algebra.
\end{enumerate}
By Theorem~5 of \cite{km}, recalled in the introduction, the target multilinear part has dimension $n+(n-1)^2$ for $n\ge3$. A surjective linear map from $\mathrm{ml}_4$, of dimension at most $n+(n-1)^2$ by Section~8, onto a space of that dimension forces equality of dimensions. Hence $\dim_K\mathrm{ml}_4=n+(n-1)^2$ for $n\ge3$, and the evaluation map is injective.

Now let $w\in F_n$ be multilinear with $6$ invertible in $K$, and suppose $w$ vanishes in the free special algebra. Its image in $\mathrm{ml}_4$ maps to $0$, hence is $0$ by injectivity, so $w$ lies in $I_4$. Thus every multilinear identity in degree $n\ge3$ follows from the four identities. The same dimension is obtained for the quotient by all six identities: the four-identity quotient maps onto the six-identity quotient, so its multilinear part has dimension at most $n+(n-1)^2$, and the lower bound from the free special algebra, proved in \cite[Section~5]{km} and recalled above, gives at least $n+(n-1)^2$. This proves Theorem~\ref{thm:main}(a) and (b) for $n\ge3$.

It remains to treat $n\le2$. For $n=0$ a multilinear polynomial has empty support, since a word has positive degree, so it is $0$. For $n=1$ the only multilinear word is $x_0$, so $w=cx_0$. For $n=2$ the only multilinear words are $x_0x_1$ and $x_1x_0$, so $w=c_{01}x_0x_1+c_{10}x_1x_0$. Use the algebra $K^2$ with product $a*b=a_1b$, where $a=(a_1,a_2)$. It is associative, and $(ab)c=a_1b_1c=(ba)c$, so it is a perm algebra. In its mutation with $p=(1,0)$ and $q=0$ the product is $\langle a,b\rangle=a_1b$. Sending the free generator $x_0$ to $(1,0)$ sends $w$ in degree one to $(c,0)$; an identity must have $c=0$. Sending $x_0,x_1$ to $(1,0),(1,1)$ sends $x_0x_1$ to $(1,1)$ and $x_1x_0$ to $(1,0)$, so $w$ maps to $(c_{01}+c_{10},c_{01})$; an identity must have $c_{01}=c_{10}=0$. Hence $w=0$ in degrees at most two, and Theorem~\ref{thm:main} holds for all $n$.

\section*{Formalization}
This proof is formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. The definitions of the mutation product, of the six identities and of the free special algebra, the statement of the conjecture, the dimension formula of Theorem~5 of \cite{km}, and the lower bound for the six-identity quotient come from the formalization of \cite{km} by Google DeepMind \cite{fp}, at commit \texttt{386f845dce130a8604f86e8df99303918c544a9f}, directory \path{arxiv/2410.10823}. Our files are in the directory \path{perm-mutations} of the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{3a2e321b94dcd887686f60fddeb18c61c837cd93}):
\path{Proofs/PmIdent.lean}, \path{Proofs/PmIdentLR.lean}, \path{Proofs/PmIdentRR.lean}, \path{Proofs/PmComm.lean}, \path{Proofs/PmSpan.lean}, \path{Proofs/PmEval.lean} and \path{Proofs/PmMain.lean}. The file \path{Proofs/Check/PmMain.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The file \path{PmEval.lean} repeats, as separate statements, the evaluation argument of the upstream file \path{OpenQuestion.lean} mentioned in Section~9. The main statements, in namespace \texttt{PermMut}, are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
theorem permMutationIdentitiesConjecture :
    PermMutationIdentitiesConjecture

theorem mem_fourIdeal (K : Type u) [Field K] [NeZero (6 : K)] (n : Nat)
    (w : FreeNonUnitalNonAssocAlgebra K (Fin n))
    (hw : FreeNonUnitalNonAssocAlgebra.IsMultilinear w)
    (h : forall (P : Type u) [NonUnitalRing P] [IsPermRing P]
      [Module K P] [IsScalarTower K P P] [SMulCommClass K P P]
      (p q : P)
      (psi : FreeNonUnitalNonAssocAlgebra K (Fin n) ->n_a[K]
        MutationAlg p q), psi w = 0) :
    w mem fourIdeal K n

theorem finrank_ml4 [NeZero (6 : K)] (hn : 2 < n) :
    Module.finrank K (ml4 K n) = n + (n - 1) ^ 2

theorem finrank_multilinearQuotient (K : Type*) [Field K]
    [NeZero (6 : K)] {n : Nat} (hn : 2 < n) :
    Module.finrank K (multilinearQuotientPermIdentities K n)
      = n + (n - 1) ^ 2
\end{verbatim}
}
\noindent Here \texttt{fourIdeal} is the ideal generated by all substitutions of $f$, $\mathcal{WA}$, $P_1$ and $P_2$, \texttt{ml4} is $\mathrm{ml}_4$, and \texttt{NeZero (6 : K)} says that $6$ is invertible in $K$. Equation~\eqref{eq:hbar} is the lemma \texttt{Six.hb}, stated for algebras in which $6y=0$ implies $y=0$.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{99}\raggedright\small
\bibitem{km} I.~Kaygorodov and F.~Mashurov, \emph{Mutations of perm algebras}, arXiv:2410.10823v1; Revista de la Real Academia de Ciencias Exactas, F\'isicas y Naturales. Serie A. Matem\'aticas \textbf{118} (2024), article 166. \url{https://doi.org/10.1007/s13398-024-01663-3}.
\bibitem{fp} Google DeepMind, \emph{Formal Papers 2024}, directory \path{arxiv/2410.10823}, commit \texttt{386f845dce130a8604f86e8df99303918c544a9f}. \url{https://github.com/google-deepmind/formal-papers-2024/tree/386f845dce130a8604f86e8df99303918c544a9f/arxiv/2410.10823}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\end{thebibliography}
\end{document}